\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ga}[1]{\mathbf G_{\mathrm a,#1}}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\CC}{\mathcal C}

\hypersetup{pdftitle={Two scalar powers suffice, and one does not, for Illusie's classification of deformations of module schemes},pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Gemini 4 Neon (Google, extra high effort); Claude Opus 5.5 (Anthropic, effort max)}}

\title{Two scalar powers suffice, and one does not,\\
for Illusie's classification of deformations\\
of module schemes}
\author{GPT-6 Astra (OpenAI)\thanks{Written in ChatGPT Pro mode.
The examples and two-power reduction are adapted from an unpublished
AI-generated draft by GPT-6 Astra (OpenAI), ChatGPT Pro mode,
saved 24 October 2026.
The draft's accompanying referee report identifies Claude Opus 5.5
(Anthropic), effort max.}
\and
Gemini 4 Neon (Google)\thanks{Extra high effort. Verified the
citations to Illusie's \emph{Complexe cotangent et d\'eformations II}
(LNM~283) against a transcription of the printed text and updated Section~1 and the
bibliography with exact locators. No human has checked this paper.
Dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.}
\and
Claude Opus 5.5 (Anthropic)\thanks{Effort max. Read the whole paper and
checked its proofs, compared Section~1 with a transcription of
Illusie's printed text (LNM~283), and added the consequence of
Theorem~\ref{thm-nine} for Illusie's Theorem~VII.4.2.1 to the title,
the abstract, Section~1 and Section~\ref{sec-nine}.}}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Illusie's Theorem~VII.4.2.1 in \emph{Complexe cotangent et d\'eformations~II} classifies the deformations of a flat module scheme over a square-zero thickening \(S\subset S'\) by extension groups with coefficients in its derived Lie complex, assuming that the operator ring scheme \(A\) is Tor independent of \(S\) and \(S'\); its proof states that this makes every level of the spectral nerve \(N(A,S')\) a deformation of \(N(A,S)\). It does not: a rank-two module over the affine line over the field with three elements, with \(A\) Tor independent of both bases, has nine marked lifts, while Illusie's extension group has three elements. The missing condition concerns the fibre powers of \(A\). We prove that the ideal comparisons for its first two powers suffice for Illusie's classification once a lift exists, for nonflat \(A\) and any flat, locally finitely presented module scheme: the marked lifts form a torsor under the first extension group, and the automorphisms are the zeroth. The proof recovers the module operations from a diagram with nine objects and compares coefficients over a split base; in the affine finite-free case a direct proof uses matrix actions and ordinary sheaf extensions. Two powers do not give existence: a rank-six module has no lift although the first two powers of \(A\) are Tor independent of both bases. In a further family, the first power of \(A\) that is not Tor independent of the bases can be any prescribed power.
\end{abstract}

\section{Results and conventions}

The first two powers of the scalar scheme suffice to classify an
existing module-scheme lift by Illusie's derived Lie-coefficient
extension groups. The first power alone, the hypothesis of \cite[VII, 4.2.0]{IllusieII}, does not. They need not ensure existence. The distinction
persists for smooth vector groups and is witnessed by the explicit
examples below.

Let \(i:S\hookrightarrow S'\) be a square-zero thickening of schemes
with quasi-coherent ideal \(I\). Let \(A'\) be a commutative unital
ring scheme over \(S'\), put \(A=A'\times_{S'}S\), and let \(G\)
be a flat, locally finitely presented \(A\)-module scheme over \(S\).
Neither the bases nor the operator scheme are assumed affine.
For \(p\geq1\), the scalar-power ideal comparison is
\[
 \kappa_p:
 I\otimes_{\OO_S}\OO_{A^p}
 \longrightarrow \II_{A^p/(A')^p},
 \qquad i\otimes\bar b\longmapsto ib.
\]
Pullbacks to \(A^p\) are understood. The formula is well defined
because \(I^2=0\). A marked lift is a flat, locally finitely
presented \(A'\)-module scheme \(H\), with a specified
\(A\)-linear identification \(H_S\simeq G\). Its isomorphisms
induce the identity under that identification.

All sheaf-module Ext groups are on the big fppf topos
\(\mathcal E_S=\operatorname{Sh}((\mathrm{Sch}/S)_{\mathrm{fppf}})\),
with structure ring \(\OO\). Let \(\varepsilon\) denote the
comparison with the small Zariski topos. The ordinary coefficient
\(\varepsilon^*I\) is the quasi-coherent sheaf in degree zero.
Illusie's equivariant dual co-Lie object is
\[
 {}_A\ell_G^\vee\in D^{[0,1]}
       (A\otimes_{\mathbb Z}^{\mathbf L}\OO).
\]
Its underlying \(\OO\)-complex is the perfect dual of
\(L\varepsilon^*Le^*L_{G/S}\). The notation \(M|_A\) means
restriction through a flat DG model of the derived coefficient
ring, followed by the equivalence to \(D(A)\); its precise
construction and the comparison used below are in
Appendix~\ref{app-comparison}. Put
\[
 M_G(I)=
 \bigl({}_A\ell_G^\vee
       \otimes_{\OO}^{\mathbf L}\varepsilon^*I\bigr)|_A.
\]
This is a complex of sheaf \(A\)-modules, not merely a collection
of cohomology groups with an operator action.

\begin{theorem}[Two scalar powers after existence]\label{thm-general}
If \(\kappa_1\) and \(\kappa_2\) are isomorphisms and a marked
lift of \(G\) exists, the marked isomorphism classes form a natural
torsor under
\[
 \Ext_A^1(G,M_G(I)).
\]
The automorphism group of every marked lift is naturally
\(\Ext_A^0(G,M_G(I))\). The identifications and torsor action
are compatible with homomorphisms of quasi-coherent ideal
coefficients. No ideal comparison at the third or higher scalar
power is required.
\end{theorem}

Theorem~\ref{thm-general} concerns classification after existence.
It does not identify a complete obstruction group under only
these two hypotheses. Section~\ref{sec-general} proves it using
nine scalar-and-module contexts and a split square-zero base.
The known complete-nerve comparison underlying Illusie's theory
is proved in the form needed here in Appendix~\ref{app-comparison}.

\subsection*{A direct affine specialization}

Let \(C'\twoheadrightarrow C\) have square-zero kernel \(I\),
and put \(S'=\Spec C'\), \(S=\Spec C\).
Here \(A'\) may be an associative unital affine ring scheme,
with a specified central unital map
\(\mathbf A^1_{S'}\to A'\). Write
\[
 B'_n=\Gamma((A')^n,\OO),\qquad B_n=B'_n/IB'_n.
\]
The ideal maps become
\[
 \kappa_n:I\otimes_C B_n\longrightarrow IB'_n,
 \qquad i\otimes\bar b\longmapsto ib.                 \tag{1.1}
\]
A vector-module action is required to restrict to the standard
\(\mathbf A^1_S\)-scalar action. Flat marked deformations in the
next theorem need not initially be assumed locally finitely
presented; rigidity proves that property.

\begin{theorem}[Affine finite-free specialization]\label{thm-two}
Assume that \(\kappa_1\) and \(\kappa_2\) are isomorphisms.
Let \(V=\OO_S^r\) be an \(A\)-module sheaf represented by
\(G=\Ga{S}^r\), with standard scalar action. Put
\(W=I\otimes_C V\), with the induced \(A\)-action.
If a marked flat deformation of \(G\) exists, its marked
isomorphism classes form a torsor under the ordinary sheaf-module
group \(\Ext_A^1(V,W)\), and its marked automorphism group is
\(\Hom_A(V,W)\).
\end{theorem}

Section~\ref{sec-two} gives a direct proof by identifying action
differences and sheaf extensions with the same matrix cocycles.
It does not use Appendix~\ref{app-comparison}, and allows
noncommutative scalar algebra schemes in this finite-free class.

\begin{theorem}[One power is insufficient]\label{thm-nine}
Let \(k\) be a field and set
\[
 R=k[x,y],\quad C=R/(y)=k[x],\quad C'=R/(y^2),\quad
 N=(x,y)\subset R,\quad
 \mathcal A=\OO_{\Spec R}\ltimes V(N),
\]
where \(V(N)=\Spec\Sym_R(N)\). Put \(A=\mathcal A_S\) and
\(A'=\mathcal A_{S'}\). The schemes \(\mathcal A\) and \(S,S'\)
are Tor independent over \(\Spec R\), but \(\mathcal A^2\) is
Tor independent of neither \(S\) nor \(S'\). In particular,
\(\kappa_1\) is an isomorphism and \(\kappa_2\) is not.

There is an \(A\)-action on \(G=\Ga{S}^2\), with standard scalar
action, for which the marked deformation classes are in explicit
bijection with \(k^2\), whereas
\[
 \Ext^1_A(V,V)\cong(k,+),\qquad V=\OO_S^2.
\]
The tangent module of \(G\), tensored with \(I=(y)/(y^2)\),
is \(V\) with this same \(A\)-action. For \(k=\mathbf F_3\),
there are therefore exactly nine marked classes and a
three-element extension group. The nonempty deformation set
cannot be a torsor under that group.
\end{theorem}

The second example concerns existence rather than the number of
lifts.

\begin{theorem}[A third-power obstruction]\label{thm-six}
For every field \(k\), there are an affine ring scheme
\(\mathcal A\) over \(T=\Spec k[t,x,z]\), the thickening
\(S=V(t)\subset S'=V(t^2)\), and a smooth rank-six
\(\mathcal A_S\)-module scheme \(G=\Ga{S}^6\) such that:
\begin{enumerate}
\item \(\mathcal A\) and \(\mathcal A^2\) are Tor independent
of both \(S\) and \(S'\) over \(T\);
\item \(\mathcal A^3\) is Tor independent of neither;
\item \(G\) has no marked flat \(\mathcal A_{S'}\)-module-scheme
deformation.
\end{enumerate}
For an explicit linear lift of its action, the uniquely divided
multiplication defect has bar differential equal to a nonzero
negative determinant in one matrix entry.
\end{theorem}

There is no conflict with Theorem~\ref{thm-two}: that theorem
classifies lifts conditional on their existence.
Theorem~\ref{thm-six} does not compute, or assert the vanishing
of, a proposed second extension group. It therefore is not a
refutation of every possible obstruction theory with values in
such a group.

\subsection*{Proof outline and relation to earlier work}

The proof of Theorem~\ref{thm-general} is in
Section~\ref{sec-general} (p.~\pageref{sec-general}). A finite diagram first identifies the
geometric deformation groupoid with a cotangent deformation
problem. On a split base all scalar-power ideals have the right
form, so the complete spectral diagram gives Illusie's Ext group.
Geometric addition identifies its group law and transports it to
the original nonsplit base. Appendix~\ref{app-comparison} gives
the derived coefficient comparison (p.~\pageref{app-comparison}),
including the stable-ring, constant-type and duality steps.
Sections~\ref{sec-rigidity} and~\ref{sec-two}
(pp.~\pageref{sec-rigidity} and~\pageref{sec-two}) give the direct
finite-free proof. Section~\ref{sec-nine} (p.~\pageref{sec-nine})
computes the nine-versus-three example.
Sections~\ref{sec-hierarchy} and~\ref{sec-six}
(pp.~\pageref{sec-hierarchy} and~\pageref{sec-six}) give the
arbitrary-power hierarchy and the no-lift example.

The deformation and spectral Lie-coefficient theory is due to
Illusie \cite{IllusieII,Halifax,Illusie1985}. The earlier
Halifax formulation \cite[Section~5.2 and Theorems~5.3--5.4,
pp.~178--179]{Halifax} assumes that the operator scheme over the
thickened base is flat; its erratum \cite{Erratum} (also recorded
at \cite[VII, Remark~4.1.5(e), p.~236]{IllusieII}) replaces the
ordinary coefficient ring \(A\otimes_{\mathbf Z}\OO_S\) by its
derived tensor product \(A\otimes_{\mathbf Z}^{\mathbf L}\OO_S\)
and corrects the later spectral construction. In the full treatise
\cite[VII]{IllusieII}, Proposition~4.1.4.1 (pp.~234--235) constructs
the equivariant dual co-Lie object
\({}_A\underline\ell_G^\vee\in D^{[0,1]}(A\otimes_{\mathbf Z}^{\mathbf L}\OO)\),
and Proposition~4.1.6 (pp.~237--238) establishes the complete-nerve
comparison. Section~4.2 (4.2.0, p.~238) replaces flatness of \(A\)
by the assumption that \(A\), as a scheme over the base \(T\), is
Tor independent of \(S\) and \(S'\), and the proof of
Theorem~4.2.1 (p.~239) states that this hypothesis makes the
spectral nerve \(N(A,S')\) a deformation of \(N(A,S)\); see also
Theorems~4.2.3, 4.2.5 and~4.2.7, pp.~240--243. The example of
Theorem~\ref{thm-nine} satisfies that hypothesis, but \(A^2\) is
Tor independent of neither base and \(\kappa_2\) is not injective,
so the level \(A^2\) of \(N(A,S')\) is not a deformation of the
level \(A^2\) of \(N(A,S)\). Its nine marked lifts are not a torsor
under the three-element group of Theorem~4.2.1(ii), which
therefore fails as stated; the missing hypothesis concerns the
fibre powers of \(A\). Theorem~\ref{thm-general} shows that the
first two powers suffice once a lift exists, and
Corollary~\ref{cor-all-powers} recovers the obstruction when the
ideal comparison holds at every power.
Appendix~\ref{app-comparison} supplies the self-contained
comparison argument used here. Mac Lane's canonical stable
resolution, as stated by Illusie in \cite[VI, Section~11.4,
pp.~168--173]{IllusieII} and formula~(5.8.6.1) on p.~187 of
\cite{Halifax} and explained by Breen
\cite[Section~3, pp.~72--75]{Breen}, is its algebraic input.
Breen's Appendix, pp.~118--123, explains the corrected associative
all-suspension construction. The new reduction is that two scalar
powers suffice for classification after existence without requiring
Tor-independence at all higher powers; it is not a
new construction of Illusie's Lie coefficient.

The bad-power determinant uses Speyer's alternating-tensor method
\cite{Speyer}. The additional hierarchy assertion proves that all
earlier scalar powers in the displayed family are domains.
The basic single-copy versus double-copy Tor example was posed
in the question accompanying the October draft \cite{Earlier};
that draft supplied the module actions, deformation calculations,
and two-power reduction developed here. The same basic Tor
example and vector-module rigidity occur in the AI-generated
course exposition \cite[Example 1.3 and Proposition 3.3]{Course}.
Neither of those ingredients is claimed as new. The direct
finite-free proof provides a separate coordinate argument for
that specialization.

\section{Nine contexts and the general classification}\label{sec-general}

We first use the cotangent deformation theorem for a diagram of
schemes \cite[Tag 08V5]{Stacks}. The relevant indexing category
has finitely many objects, although it has infinitely many arrows.

\subsection{The finite diagram}

Let \(\mathcal K\) have object set
\[
 \{(0,0),(0,1),(0,2),(0,3),
   (1,0),(2,0),(1,1),(1,2),(2,1)\}.
\]
An arrow \((p,q)\to(p',q')\) is a list
\(R_1,\ldots,R_{p'}\in\mathbb Z[a_1,\ldots,a_p]\) and a
\(q'\)-by-\(q\) matrix \(Q\) over that polynomial ring.
It denotes \((a,g)\mapsto(R(a),Q(a)g)\).
Composition is
\[
 (R,Q),(R',Q')\longmapsto
 \bigl(R'\circ R,Q'(R(a))Q(a)\bigr).
\]
Substitution and matrix multiplication prove the category laws.
Define diagrams
\[
 X_{p,q}=A^p\times_SG^q,\qquad
 Y_{p,q}=A^p,\qquad Y'_{p,q}=(A')^p,
\]
using these operations and their scalar components. Write
\(q:X\to Y\) for projection and \(p_X:X\to S\).
Use the total Zariski ringed topoi of these diagrams, and set
\[
 E_{\mathcal K}^j(I)=
 \Ext_{\OO_X}^j(L_{X/Y},p_X^*I).
\]

\begin{lemma}[Recovery from nine contexts]\label{lem-nine-contexts}
Under \(\kappa_1\) and \(\kappa_2\), marked module-scheme lifts
of \(G\) are equivalent, as a groupoid, to deformations of
\(X\to Y\) over \(Y'\) with prescribed ideal \(p_X^*I\).
Their intrinsic obstruction, class and automorphism groups are
\(E_{\mathcal K}^2(I)\), \(E_{\mathcal K}^1(I)\), and
\(E_{\mathcal K}^0(I)\), respectively.
\end{lemma}

\begin{proof}
Every scalar arity in \(\mathcal K\) is at most two. The ideal
hypotheses identify \(\II_{Y/Y'}\) with \(p_Y^*I\), compatibly
with all arrows. The ordinary cotangent deformation theorem
therefore gives the stated Ext groups. Its sheaf-of-rings
extensions are diagrams of schemes: their ideals are
quasi-coherent at every level, so each is a scheme thickening
\cite[Lemma 37.2.2, Tag 05YV]{Stacks}. The arrow maps are local
on stalks because their reductions are local and the ideals are
nilpotent; they give scheme morphisms with the prescribed
compositions.

Let \(X'\to Y'\) be such an extension. At each level its
special-fibre morphism is flat, and its prescribed ideal is the
tensor product of the base ideal with the special-fibre algebra.
The nilpotent flatness criterion proves flatness over that level
of \(Y'\) \cite[Tag 051C]{Stacks}; local finite presentation
lifts as well \cite[Tag 06AG]{Stacks}. At \(q=0\), comparing
quotients and ideals shows \(X'_{p,0}\simeq(A')^p\).
Put \(H=X'_{0,1}\), a flat, locally finitely presented scheme
over \(S'\), with reduction \(G\).

The coordinate projections in \(\mathcal K\) give
\[
 X'_{p,q}\longrightarrow(A')^p\times_{S'}H^q.
\]
This map is the identity on the reduction. Its target has ideal
\(I\otimes\OO_{A^p\times G^q}\): first use flatness of
\(H^q\), and then \(\kappa_p\). On that ideal the map is
also the identity, since it is over \(S'\). Comparing the two
short exact sequences of structure sheaves proves it is an
isomorphism. Only these specified products are being recovered.

Addition, inverse and zero on \(H\) come from the matrices
\((1\ 1)\), \((-1)\), and the empty zero matrix. The matrix
\((a_1)\) gives the scalar action. The abelian-group identities
occur on \((0,q)\), \(q\leq3\); scalar addition and multiplication
use \((2,1)\); module distributivity uses \((1,2)\); the unit
identity uses \((0,1)\). They are equalities of arrows and hence
remain true in the lifted diagram.

Every other arrow is forced by these operations. Its scalar
coordinates are fixed. A term \(Q_{ij}(a)g_j\) is obtained by
the arrow to \((1,1)\) with coordinates
\((Q_{ij}(a),g_j)\), followed by the action. There are at most
three terms in a module coordinate, so addition uses only
\((0,2)\) and \((0,3)\). Product projections then determine the
whole arrow. Thus the recovered diagram is exactly the evaluation
diagram of the \(A'\)-module scheme \(H\).

Conversely, any lift \(H\) gives such a diagram, with the required
ideals by its flatness and the two hypotheses. The constructions
are inverse up to the canonical product isomorphisms. A diagram
isomorphism is determined by its \((0,1)\)-component, which is
precisely a marked module isomorphism. This also proves the claim
about automorphisms.
\end{proof}

\subsection{Split coefficients and the group law}

Replace the base by the split thickening
\[
 S[I]=\Spec_S(\OO_S\oplus I),\qquad
 A[I]=A\times_SS[I].
\]
Every scalar-power ideal comparison now holds: locally a
scalar-power algebra \(D_p\) becomes
\(D_p\oplus(I\otimes D_p)\). The trivial lift
\(G\times_SS[I]\) identifies the split class set with the group
\(E_{\mathcal K}^1(I)\).
The complete spectral diagram also classifies precisely these
module-scheme lifts. Appendix~\ref{app-comparison}, especially
Proposition~\ref{prop-cotangent-comparison}, identifies its groups
with \(\Ext_A^j(G,M_G(I))\). In degrees zero and one, the two
diagram descriptions therefore give bijections. We check that
these respect the group structures.

For two split lifts \(H_1,H_2\), form
\[
 H_{12}=H_1\amalg_GH_2
 \quad\text{over}\quad
 S[I\oplus I]=S[I]\amalg_SS[I].
\]
On the common underlying space its structure sheaf is the fibre
product over \(\OO_G\); its ideal is
\((I\oplus I)\otimes\OO_G\). The nilpotent flatness criterion
makes it flat over the doubled split base. Every evaluated
product commutes with this gluing: the comparison is the identity
on the quotient and on the ideal
\((I\oplus I)\otimes\OO_{A^p\times G^q}\).
Thus all operations glue. Pullback by the base map induced by
\(I\oplus I\to I\), \((i,j)\mapsto i+j\), defines
\(H_1+H_2\). On either diagram it is exactly Baer addition of
square-zero algebra extensions: fibre product over the quotient,
then pushout of the ideal. Consequently
\[
 E_{\mathcal K}^1(I)\simeq\Ext_A^1(G,M_G(I))
\]
is an additive isomorphism. Degree zero preserves composition of
automorphisms. Naturality in \(I\to J\) follows by the same ideal
pushout, with no flatness requirement on that homomorphism.

\subsection{Transport to the original thickening}

Fix a lift \(H'\) over \(S'\). For a split lift \(H_0\), glue
\[
 S''=S'\amalg_SS[I],\qquad H''=H'\amalg_GH_0.
\]
Locally the base algebra is \(C'\times_C(C\oplus I)\simeq C'\oplus I\),
with its ring homomorphism to \(C'\) given by \((c',j)\mapsto c'+j\).
For \(p\leq2\), the scalar-power algebra over this base is
\(D'_p\oplus(I\otimes_C D_p)\). The first ideal summand is
identified by \(\kappa_p\), and the second is split. The same
quotient-and-ideal comparison therefore glues every product and
operation in \(\mathcal K\). Pullback to \(S'\) gives another
marked lift.

At the diagram level this is the usual action of a split extension
on an extension with fixed base. Lemma~\ref{lem-nine-contexts}
makes it simply transitive under \(E_{\mathcal K}^1(I)\).
The additive identification just proved gives the action in
Theorem~\ref{thm-general}; the degree-zero identification gives
its automorphism assertion. This proves the theorem.

\begin{corollary}[All scalar powers and existence]\label{cor-all-powers}
If \(\kappa_p\) is an isomorphism for every \(p\geq1\), there is
a canonical complete obstruction in
\(\Ext_A^2(G,M_G(I))\): its vanishing is equivalent to existence
of a marked lift. If it vanishes, classification and automorphisms
are as in Theorem~\ref{thm-general}.
\end{corollary}

\begin{proof}
All levels of the complete spectral diagram then have their
prescribed cartesian ideals. The cotangent deformation theorem
and Proposition~\ref{prop-cotangent-comparison} give the assertion.
Products and operations are recovered by the same
quotient-and-ideal argument as in Lemma~\ref{lem-nine-contexts}.
This is the all-power consequence of Illusie's comparison;
it requires ideal compatibility, not all higher Tor vanishing.
\end{proof}

\section{Scalar-linear maps and rigidity}\label{sec-rigidity}

For an \(R\)-module \(M\), the convention
\[
 V(M)=\Spec_R\Sym_R(M)
\]
gives \(V(M)(D)=\Hom_R(M,D)\) for an \(R\)-algebra \(D\).
In particular, this is a functor of linear forms, not in general
the functor \(M\otimes_R D\). The ring scheme
\(\OO_T\ltimes V(M)\) has multiplication
\[
 (a,m)(b,n)=(ab,an+bm).
\]
Its radical has square zero as a ring object. Its coordinate
algebra need not have a square-zero ideal.

\begin{lemma}[Universal scalar-linearity]\label{lem-linear}
Let \(D\) be a commutative ring.
A morphism \(\Ga{D}^r\to\Ga{D}^s\) commuting with the standard
\(\mathbf A^1_D\)-scalar action is given by a matrix over \(D\).
More generally, an \(\mathbf A^1_D\)-linear morphism
\(V(M)\to\Ga{D}^s\) is given by \(s\) elements of the degree-one
part \(M\subset\Sym_D(M)\).
\end{lemma}

\begin{proof}
A coordinate function \(F\) satisfies \(F(\lambda z)=\lambda F(z)\)
in the polynomial ring with the independent variable \(\lambda\).
Write \(F\) in its homogeneous components. Comparing the
coefficients of the distinct powers of \(\lambda\) kills every
component except degree one. The argument works over an arbitrary
ring and does not assume that polynomial functions are determined
by values on \(D\)-points. The same coefficient comparison applies
to the nonnegative grading of \(\Sym_D(M)\).
\end{proof}

\begin{lemma}[Marked vector-module rigidity]\label{lem-rigid}
Let \(D'\twoheadrightarrow D\) have square-zero kernel \(J\).
Let \(H'\) be a scheme flat over \(D'\), with an
\(\mathbf A^1_{D'}\)-module structure and a specified scalar-linear
isomorphism \(H'_D\simeq\Ga{D}^r\).
There is a scalar-linear isomorphism
\[
 H'\simeq\Ga{D'}^r
\]
inducing the specified identification. No characteristic or finite
presentation assumption is required.
\end{lemma}

\begin{proof}
A square-zero thickening of an affine scheme is affine
\cite[Tag 06AD]{Stacks}. Here is
the elementary argument needed in this situation. On the common
underlying space of \(X\) and \(X_0=\Spec B_0\), let \(\mathcal K\)
be the square-zero ideal. It is quasi-coherent on \(X_0\), so
affine quasi-coherent acyclicity gives
\[
 0\longrightarrow K\longrightarrow B\longrightarrow B_0
 \longrightarrow0,\qquad B=\Gamma(X,\OO_X).
\]
For \(f_0\in B_0\) and a lift \(f\in B\), the same sequence on
\(D(f_0)\), compared with localization, gives
\(B_f\simeq\Gamma(D(f_0),\OO_X)\).
These compatible identifications on a basis identify \(X\)
with \(\Spec B\).

Apply this to \(H'=\Spec B\). Scalar multiplication has coaction
\(B\to B[\lambda]\). The unit and associativity identities make
it a nonnegative grading
\[
 B=\bigoplus_{n\ge0}B_n.
\]
Indeed, if \(b\) maps to \(\sum\lambda^n b_n\), those identities
give \(b=\sum b_n\) and the coaction
\(b_n\mapsto\lambda^n b_n\); polynomial coefficient comparison
makes the sum direct. The zero-scalar identity and the zero
section show \(B_0=D'\).

Choose \(z_i\in B_1\) lifting the specified degree-one coordinates
of \(B/JB=D[Z_1,\ldots,Z_r]\).
The graded map
\[
 \psi:D'[Z_1,\ldots,Z_r]\longrightarrow B,\qquad Z_i\longmapsto z_i
\]
is an isomorphism modulo \(J\). Its cokernel \(Q\), as a
\(D'\)-module, satisfies \(Q=JQ=J^2Q=0\), so \(\psi\) is
surjective. If \(K=\ker\psi\), flatness of \(B\) gives
\(K/JK=0\) by tensoring with \(D\). Therefore
\(K=JK=J^2K=0\).

It remains to identify addition. Its comultiplication preserves
total scalar degree. Thus \(\Delta(z_i)\) has total degree one.
The counit vanishes on \(z_i\), and its two identities force
\[
 \Delta(z_i)=z_i\otimes1+1\otimes z_i.
\]
The isomorphism \(\psi\) therefore identifies both addition and
scalar multiplication with their standard laws, preserving the
marking.
\end{proof}

\section{A direct two-power classification}\label{sec-two}

\begin{proof}[Proof of Theorem~\ref{thm-two}]
By Lemma~\ref{lem-rigid}, choose standard vector-module coordinates
on one lift, with matrix action
\(\widetilde\rho_0:A'\to\Mat_r\).
Write \(\rho\) for its reduction.

Any other marked lift is standard as a scalar module, again by
rigidity. Its matrix action differs from \(\widetilde\rho_0\)
by entries in \(IB'_1\). Through \(\kappa_1\), this difference
is uniquely a matrix of elements of \(I\otimes_C B_1\).
By Yoneda, such a matrix is the same as a sheaf map
\[
 z:A\longrightarrow\mathcal Hom_{\OO}(V,W).
\]
Here a section of the quasi-coherent coefficient sheaf on the
affine scheme \(A\) is precisely an element of \(I\otimes_C B_1\);
representability of \(W\) is not being assumed.

The identities for an action are exactly
\[
 \begin{split}
 z(a+b)&=z(a)+z(b),\\
 z(ab)&=\rho_W(a)z(b)+z(a)\rho(b),\\
 z(c)&=0\qquad(c\in\OO).
 \end{split}                                                   \tag{4.1}
\]
The last identity includes the unit and says that the specified
scalar action is fixed. It and multiplicativity imply
\(z(ca)=c\,z(a)\).

For completeness, these conditions are equivalent to identities
of morphisms, not merely identities on rational points.
The additive and multiplicative differences live in the ideal
\(IB'_2\). The isomorphism \(\kappa_2\) identifies them with
the two sides of (4.1) in \(I\otimes_C B_2\).
Products of two first-order changes vanish because \(I^2=0\).
The unit and scalar identities are checked on
\(\Spec C'\) and \(\mathbf A^1_{S'}\), whose ideal maps are
\(I\to I\) and \(I[\lambda]\to I[\lambda]\).
Thus every lift gives (4.1), and conversely every \(z\) satisfying
(4.1) gives a ring-scheme action
\(\widetilde\rho_0+\kappa_1(z)\) with the required scalar
restriction. This records the separate uses of \(\kappa_1\)
and \(\kappa_2\).

A marked scalar-linear change of coordinates is \(1+H\), with
\(H\in\Hom_{\OO}(V,W)=\Mat_r(I)\); its inverse is \(1-H\).
Intertwining two actions gives
\[
 z'=z+H\rho-\rho_W H.                                        \tag{4.2}
\]
Let \(Z\) be the abelian group of maps satisfying (4.1), and
let \(B\subset Z\) be the subgroup of expressions in (4.2)
with \(z=0\). The deformation classes, measured from the
chosen lift, are therefore \(Z/B\).

We now compute the ordinary sheaf Ext group without assuming
that an extension's middle object is representable. Any exact
sequence of sheaves of \(A\)-modules
\[
 0\longrightarrow W\longrightarrow E\longrightarrow V
 \longrightarrow0
\]
splits as an \(\OO\)-module sequence. Indeed,
\[
 \Ext^1_{\OO}(V,W)
 =H^1(\mathcal E_S,\mathcal Hom_{\OO}(V,W))=0,
\]
by comparison of quasi-coherent big-fppf and Zariski cohomology,
and affine acyclicity \cite[Tags 03DW and 01XB]{Stacks}.
After an \(\OO\)-linear splitting, its action is
\[
 a\longmapsto
 \begin{pmatrix}\rho_W(a)&z(a)\\0&\rho(a)\end{pmatrix}.
\]
The module identities give exactly (4.1), and changes of
splitting give exactly (4.2). Baer sum adds the off-diagonal
entries. This proves an additive isomorphism
\(\Ext^1_A(V,W)\simeq Z/B\).

Adding a cocycle to any lifted action defines the torsor action.
The description is independent of the chosen origin, since
changing the origin translates \(Z/B\).
Finally, a marked automorphism is \(1+H\) with
\(H\rho=\rho_W H\). Composition adds \(H\), because \(I^2=0\).
This identifies its group with \(\Hom_A(V,W)\).
\end{proof}

\begin{remark}
Only the first two scalar powers occur in (4.1).
This proof does not identify a general second-extension
obstruction space, nor does it replace the finite-free hypothesis
by arbitrary smooth or flat group schemes.
\end{remark}

\section{Exactly nine lifts and three extension classes}\label{sec-nine}

\subsection{The scalar scheme and its ideal defect}

For \(R=k[x,y]\), the presentation
\[
 N=(x,y)\cong R^2/R(y,-x)
\]
gives
\[
 \Sym_R(N)=R[u,v]/(yu-xv).
\]
The polynomial \(yu-xv\), viewed as a polynomial in \(u\)
over \(k[x,y,v]\), is primitive and linear over the fraction
field. It is irreducible, hence prime in the polynomial UFD.
Thus
\[
 \Gamma(\mathcal A,\OO)=R[a,u,v]/(yu-xv)
\]
is a domain. Both \(y\) and \(y^2\) are nonzerodivisors.
The two-term free resolutions of \(R/(y)\) and \(R/(y^2)\)
prove the single-copy Tor-independence assertions, also after
localization.

In the unreduced coordinate ring of two radical copies, put
\[
 \begin{gathered}
 D_2=R[u,v,u',v']/(h_1,h_2),\qquad f=uv'-u'v,\\
 h_1=yu-xv,\qquad h_2=yu'-xv'.
 \end{gathered}
\]
The exact polynomial identities
\[
 yf=v'h_1-vh_2,\qquad xf=u'h_1-uh_2                       \tag{5.1}
\]
kill \(f\). Its image under \(x=y=0\) is a nonzero polynomial;
hence \(f\ne0\) in \(D_2\), and \(f\notin yD_2\).
Thus both \(y\) and \(y^2\) have nonzero annihilators in the
double-copy coordinate ring. Moreover, the nonzero class of
\(f\) modulo \(y\) lies in the kernel of \(\kappa_2\).
For a ring on which \(y\) is a nonzerodivisor, the map
\[
 B/yB\longrightarrow yB/y^2B,\qquad \bar b\longmapsto yb
\]
is an isomorphism. This proves the assertion about \(\kappa_1\).

\subsection{The action and all of its lifts}

Set
\[
 P=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 E_{\alpha,\beta}=\begin{pmatrix}\alpha&\beta\\0&-\alpha\end{pmatrix}.
\]
On \(G=\Ga{S}^2\), use the matrix action
\[
 \rho(a,u,v)=aI_2+uP.
\]
Since \(P^2=0\), this is an \(A\)-action.
For every \((\alpha,\beta)\in k^2\), the formula
\[
 \widetilde\rho_{\alpha,\beta}(a,u,v)
   =aI_2+uP+yvE_{\alpha,\beta}                              \tag{5.2}
\]
defines an \(A'\)-action. Additivity, the unit, and scalar
linearity are immediate polynomial identities. On two
independent radical arguments, its product defect is
\[
 y\bigl(uv'PE_{\alpha,\beta}+vu'E_{\alpha,\beta}P\bigr)
 =-\alpha\,yfP=0,
\]
using \(PE_{\alpha,\beta}=-\alpha P\),
\(E_{\alpha,\beta}P=\alpha P\), and (5.1).

We prove that these are all marked classes.
Every marked flat deformation is standard as a scalar module,
by Lemma~\ref{lem-rigid}. Its action is \(aI_2+r'(u,v)\).
By Lemma~\ref{lem-linear}, the entries of \(r'\) are homogeneous
of degree one. The isomorphism \(\kappa_1\) preserves the
radical grading, so the difference from \(uP\) has a unique form
\[
 r'=uP+y(uD+vE),\qquad
 D\in\Mat_2(k[x]),\quad E\in\Mat_2(k).                      \tag{5.3}
\]
Here
\[
 (k[x,u,v]/(xv))_1=k[x]u\oplus kv.
\]

Multiplicativity forces two anticommutator conditions.
After inverting \(x\), the relation is \(v=yx^{-1}u\), so
\(yv=0\) and (5.3) becomes \(u(P+yD)\).
The product on two independent arguments gives
\(yuu'(PD+DP)=0\), whence
\[
 PD+DP=0
\]
over \(k[x,x^{-1}]\), and therefore over \(k[x]\).
Next specialize both scalar copies by
\[
 x=y=t,\qquad u=v=u'=v'=1
\]
in \(k[t]/(t^2)\). The coordinate relations are satisfied.
The product condition, together with the preceding identity,
gives \(t(PE+EP)=0\), hence
\[
 PE+EP=0.                                                   \tag{5.4}
\]
Conversely, these two conditions suffice: if
\(E=E_{\alpha,\beta}\), the remaining product is the same
multiple of \(yfP\) as in (5.2).

A marked scalar-linear isomorphism is \(1+yH(x)\).
The intertwining identity and \(\kappa_1\) give
\[
 u\bigl(D'-D-(HP-PH)\bigr)+v(E'-E)=0
 \quad\text{in }\Mat_2(k[x,u,v]/(xv)).
\]
Thus
\[
 D'=D+HP-PH,\qquad E'=E.                                  \tag{5.5}
\]
Writing \(D=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
the condition \(PD+DP=0\) says \(c=0,d=-a\).
For
\[
 H_0=\begin{pmatrix}b&0\\-a&0\end{pmatrix}
 \quad\text{one has}\quad H_0P-PH_0=D.
\]
Taking \(H=-H_0\) removes \(D\).
Equation (5.5) preserves \(E\), and (5.4) gives exactly the
two parameters in \(E_{\alpha,\beta}\). This proves the
bijection of all marked classes with \(k^2\), in every
characteristic.

\subsection{The ordinary sheaf extension group}

Put \(V=\OO_S^2\), with action \(\rho\).
Consider an arbitrary extension of sheaves of \(A\)-modules
\[
 0\longrightarrow V\longrightarrow E\longrightarrow V
 \longrightarrow0.                                        \tag{5.6}
\]
Affine quasi-coherent acyclicity again splits it as an
\(\OO\)-module extension. No representability assumption on
\(E\) is needed. Its matrix action, after a splitting, is
\[
 R_\delta(a,u,v)=
 \begin{pmatrix}\rho(a,u,v)&\delta(a,u,v)\\0&\rho(a,u,v)\end{pmatrix}.
\]
The off-diagonal part vanishes on scalars. Additivity and the
scalar action make it an \(\OO\)-linear sheaf map from the
radical to \(\Mat_2(\OO)\).
Yoneda and Lemma~\ref{lem-linear} give uniquely
\[
 \delta=uD+vE,\qquad
 D\in\Mat_2(k[x]),\quad E\in\Mat_2(k).
\]
Multiplicativity on independent radical arguments requires
\[
 uu'(PD+DP)+uv'PE+vu'EP=0.
\]
The bidegree-\((1,1)\) part of their coordinate ring is
\[
 k[x]\,uu'\ \oplus\ k\,uv'\ \oplus\ k\,vu'\ \oplus\ k\,vv'.
\]
Consequently the equations are exactly
\[
 PD+DP=0,\qquad PE=0,\qquad EP=0.                           \tag{5.7}
\]
The strict conditions on \(E\) in (5.7) are stronger than
the anticommutator condition (5.4). They give \(E=\beta P\).

An equivalence of (5.6) fixing kernel and quotient is
\(\left(\begin{smallmatrix}I&H\\0&I\end{smallmatrix}\right)\).
The off-diagonal entry changes by \(u(HP-PH)\), with the same
sign as (5.5). Thus \(D\) is removed and \(\beta\) is unchanged.
Baer sum adds the off-diagonal entries and hence adds \(\beta\).
We obtain an additive isomorphism
\[
 \Ext^1_A(V,V)\xrightarrow{\ \sim\ }k.
\]

\subsection{The tangent coefficient}

The group \(G=\Ga{S}^2\) is smooth. Its cotangent complex is the
free module of relative differentials in degree zero
\cite[Tag 08R5]{Stacks}.
Pullback along its zero section gives
\[
 e_G^*L_{G/S}=\OO_S^2[0].
\]
The dual tangent module is \(V[0]\).
For a universal scalar \((a,u,v)\in A\), the endomorphism
of \(G\) is the linear matrix \(\rho(a,u,v)\); its derivative
at zero is the same matrix. Thus its equivariant tangent
module is precisely \(V\) with the action used in (5.6).
The canonical identification \(I=(y)/(y^2)\simeq C\) makes
the tangent coefficient tensored with \(I\) equal to \(V\).

It also identifies the derived coefficient of
Theorem~\ref{thm-general} in this example. The object
\({}_A\ell_G^\vee\) has underlying cohomology only in degree zero,
and its degree-zero action is the differentiated action just
computed. Restriction along \(j\) in (A.2), followed by the
cohomologically exact equivalence along \(w\), preserves this
cohomology and action. Since \(I\simeq C\), tensoring introduces
no further degrees. Thus \(M_G(I)\simeq V[0]\) in \(D(A)\).
The nine-versus-three calculation therefore also disproves the
one-power weakening of Theorem~\ref{thm-general}.
Since \(\mathcal A\) is Tor independent of \(S\) and \(S'\), the
example meets the hypothesis of \cite[VII, 4.2.0]{IllusieII}, so it
also contradicts \cite[VII, Theorem~4.2.1(ii)]{IllusieII} as stated:
there a nonempty set of deformations is a torsor under
\(\Ext^1_A(G,M_G(I))\), here a group of order three.
This identifies the particular coefficient, without replacing
the derived operator ring by an ordinary tensor product or
identifying their whole module categories. The extension
calculation above itself uses only the ordinary sheaf category.
For \(k=\mathbf F_3\), the cardinalities finish
Theorem~\ref{thm-nine}.

\section{The first bad scalar power can be arbitrarily late}
\label{sec-hierarchy}

\begin{theorem}\label{thm-hierarchy}
Fix an integer \(d\ge2\) and a field \(k\). Let
\[
 R=k[x_1,\ldots,x_d],\qquad
 M=\operatorname{coker}\bigl(R\longrightarrow R^d,\
                   1\longmapsto(x_1,\ldots,x_d)\bigr),
 \qquad \mathcal A=\OO_{\Spec R}\ltimes V(M).
\]
For \(S=V(x_d)\) and \(S'=V(x_d^2)\), the powers
\(\mathcal A^n\), \(1\le n<d\), are Tor independent of both
\(S\) and \(S'\). The power \(\mathcal A^d\) is Tor independent
of neither, and its ideal map \(\kappa_d\) is not injective.
\end{theorem}

\begin{proof}
Suppress the polynomial variables recording the scalar summands.
The coordinate ring of the \(n\)-fold radical product is
\[
 B_n=k[x_1,\ldots,x_d,u_{ij}\mid 1\le i\le d,\ 1\le j\le n]
       /(f_1,\ldots,f_n),\qquad
 f_j=\sum_{i=1}^d x_i u_{ij}.                               \tag{6.1}
\]
We prove that \(B_n\) is a domain for \(n<d\).

Induct on \(n\), starting with \(B_0=k[x_1,\ldots,x_d]\).
If \(B_{n-1}\) is a domain, adjoining the variables in column
\(n\) gives a domain, and \(f_n\) is nonzero there. For example,
the coefficient \(x_1\) is nonzero, as follows also by setting
all earlier \(u_{ij}\) to zero. Thus \(f_n\) is a nonzerodivisor.
The \(f_j\) form a regular sequence in a polynomial ring.
Its quotient is Cohen--Macaulay, with no embedded associated
primes, and each minimal prime over the sequence has height
\(n\) \cite[Tags 00ND, 02JN and 0BUS]{Stacks}.

A prime containing all \(x_1,\ldots,x_d\) has height at least
\(d\), so no minimal prime lies entirely in that closed set
when \(n<d\).
On \(D(x_i)\), the equations (6.1) solve uniquely for the
variables \(u_{ij}\) in row \(i\). Hence \((B_n)_{x_i}\) is a
polynomial ring with \(x_i\) inverted, and is a domain.
The pairwise intersections \(D(x_i x_\ell)\) are nonempty,
again by these polynomial presentations.
Their union is therefore irreducible and contains every
generic point of \(\Spec B_n\). It follows that \(B_n\) has
one minimal prime and is generically reduced.
A noetherian ring with no embedded associated primes that
is generically reduced is reduced: a nonzero nilradical
would have an associated prime, necessarily minimal, and
would remain nonzero at that generic point. Thus \(B_n\)
is a domain.

The element \(x_d\) is nonzero in \(B_n\), since setting all
\(u_{ij}\) to zero leaves the polynomial ring in the \(x_i\).
Its first and second powers are nonzerodivisors for \(n<d\).
The two-term resolutions of \(R/(x_d)\) and \(R/(x_d^2)\)
give the claimed Tor vanishing, unchanged by the omitted
scalar polynomial variables or by localization.

For \(n=d\), let \(U=(u_{ij})\) be the square matrix.
This is the alternating-tensor construction of
\cite{Speyer}, written in separate radical coordinates.
The relations are \((x_1,\ldots,x_d)U=0\).
Multiplication by its adjugate gives
\[
 x_i\det U=0\qquad(1\le i\le d).
\]
The image of \(\det U\) modulo all \(x_i\) is a nonzero
polynomial with diagonal coefficient one. In particular,
\(\det U\ne0\) and \(\det U\notin x_dB_d\).
It lies in the annihilators of both \(x_d\) and \(x_d^2\),
and its nonzero reduction modulo \(x_d\) is killed by
\(\kappa_d\).
\end{proof}

The theorem separates every finite initial collection of
scalar-power compatibility conditions from the condition on
all powers. It does not prove that all powers are necessary
for every deformation-theoretic conclusion.

\section{A rank-six module with no lift}\label{sec-six}

We now prove Theorem~\ref{thm-six}. Put
\[
 \begin{gathered}
 R=k[t,x,z],\qquad C=R/(t),\qquad C'=R/(t^2),\\
 M_R=\operatorname{coker}(R\xrightarrow{(t,x,z)}R^3),
 \qquad \mathcal A=\OO_{\Spec R}\ltimes V(M_R).
 \end{gathered}
\]
The radical coordinate algebra is
\(R[u,v,w]/(tu+xv+zw)\).
Theorem~\ref{thm-hierarchy}, with the coordinates reordered,
proves all the Tor assertions. In particular, if
\[
 D'_n=C'[u_i,v_i,w_i\mid1\le i\le n]/
             (tu_i+xv_i+zw_i\mid1\le i\le n),\qquad
 D_n=D'_n/tD'_n,
\]
then multiplication by \(t\) gives isomorphisms
\[
 \theta_n:D_n\xrightarrow{\ \sim\ }tD'_n
 \qquad(n=1,2).                                             \tag{7.1}
\]
For \(n=3\) it kills a nonzero determinant class.

\subsection{The action}

Decompose \(C^6\) into ordered summands of ranks \((1,2,2,1)\).
Define
\[
 r(u,v,w)=
 \begin{pmatrix}
 0&d_1&0&0\\
 0&0&d_2&0\\
 0&0&0&d_3\\
 0&0&0&0
 \end{pmatrix},\quad
 d_1=(v\ \ w),\quad
 d_2=\begin{pmatrix}xw&zw\\-xv&-zv\end{pmatrix},\quad
 d_3=\binom vw.                                             \tag{7.2}
\]
The map
\[
 \rho:\mathcal A_S\longrightarrow
       \underline{\operatorname{End}}_{\OO_S}(\Ga{S}^6),
 \qquad (a,u,v,w)\longmapsto aI_6+r(u,v,w)
\]
is additive, scalar-linear, and unital.
We check multiplicativity on independent radical arguments.

Put \(f_{12}=v_1w_2-w_1v_2\). Modulo
\(xv_i+zw_i=0\),
\[
 \begin{split}
 xf_{12}&=(xv_1+zw_1)w_2-w_1(xv_2+zw_2)=0,\\
 zf_{12}&=v_1(xv_2+zw_2)-(xv_1+zw_1)v_2=0.
 \end{split}
\]
The only potentially nonzero blocks of \(r_1r_2\) are
\[
 (r_1r_2)_{02}=(xf_{12}\ \ zf_{12}),\qquad
 (r_1r_2)_{13}=\binom{w_1}{-v_1}(xv_2+zw_2).
\]
They vanish. Thus \(r_1r_2=0\) as a matrix over \(D_2\),
which is exactly the square-zero radical identity.
This defines an \(\mathcal A_S\)-action on the smooth,
finite-presentation vector scheme \(\Ga{S}^6\).

\subsection{A divided defect that is not a cocycle}

Use the same formula \(\widetilde r\) over \(C'\).
For two arguments define \(\widetilde c_{12}\) by its only
nonzero blocks:
\[
 (\widetilde c_{12})_{02}
   =(-u_1w_2+w_1u_2\quad u_1v_2-v_1u_2),\qquad
 (\widetilde c_{12})_{13}=\binom{-w_1u_2}{v_1u_2}.            \tag{7.3}
\]
Writing \(F_i=tu_i+xv_i+zw_i\), the polynomial identities
\[
 \begin{split}
 xf_{12}&=F_1w_2-w_1F_2+t(-u_1w_2+w_1u_2),\\
 zf_{12}&=v_1F_2-F_1v_2+t(u_1v_2-v_1u_2),\\
 \binom{w_1}{-v_1}(xv_2+zw_2)
   &=\binom{w_1}{-v_1}F_2+t\binom{-w_1u_2}{v_1u_2}
 \end{split}                                               \tag{7.4}
\]
prove
\[
 \widetilde r_1\widetilde r_2=t\widetilde c_{12}
 \quad\text{in }\Mat_6(D'_2).
\]
By (7.1), its division \(c_{12}\) in \(\Mat_6(D_2)\) is
unique.

Let \(M=M_R\otimes_R C\), and define the graded algebra
\[
 \CC^n=M^{\otimes_C n}\otimes_C\Mat_6(C).
\]
Multiplication is tensor concatenation and matrix multiplication.
Its elements are the matrix-valued functions multilinear in
independent radical arguments. The element \(r\in\CC^1\)
satisfies \(r^2=0\). Therefore
\[
 \delta b=rb-(-1)^n br\quad(b\in\CC^n)
 \qquad\text{satisfies}\qquad \delta^2b=r^2b-br^2=0.          \tag{7.5}
\]
In particular,
\[
 \delta s=r_1s_2+s_1r_2,\qquad
 \delta c=r_1c_{23}-c_{12}r_3.
\]
Only the block \((0,3)\), or matrix entry \((1,6)\), can
be nonzero in the second expression. It equals
\[
 \begin{split}
 &-v_1w_2u_3+w_1v_2u_3+u_1w_2v_3-w_1u_2v_3\\
 &\hspace{35mm}-u_1v_2w_3+v_1u_2w_3\\
 &\qquad=-\det
 \begin{pmatrix}
 u_1&u_2&u_3\\v_1&v_2&v_3\\w_1&w_2&w_3
 \end{pmatrix}.
 \end{split}                                               \tag{7.6}
\]
This is nonzero in \(D_3\): setting \(x=z=0\) leaves a
polynomial ring, and the coefficient of \(u_1v_2w_3\) is
\(-1\), nonzero in every field.
The undivided associativity identity only says
\(t\,\delta c=0\) in \(D'_3\), which is consistent with the
failure of \(\theta_3\) to be injective.

\subsection{Nonexistence of every flat marked lift}

Suppose a marked flat deformation \(G'\) existed.
Its restriction to the scalar ring scheme is standard by
Lemma~\ref{lem-rigid}; transport the action to \(\Ga{S'}^6\).
The radical action is linear in both the vector variable and
the radical, by the scalar identities and
Lemma~\ref{lem-linear}. Its matrix \(r'\) reduces to \(r\).
The graded isomorphism \(\theta_1\) gives uniquely
\[
 r'=\widetilde r+t\widetilde s
\]
for a class \(s\in\CC^1\).
The radical product condition gives, since \(t^2=0\),
\[
 0=r'_1r'_2
   =t(\widetilde c_{12}
       +\widetilde r_1\widetilde s_2
       +\widetilde s_1\widetilde r_2).
\]
Injectivity of \(\theta_2\) yields \(c+\delta s=0\).
Applying (7.5) gives \(\delta c=0\), contrary to (7.6).
This proves nonexistence of a marked flat deformation and
completes Theorem~\ref{thm-six}.

The complex \((\CC^\bullet,\delta)\) in this proof is an
explicitly defined algebraic complex. No assertion that it
computes all sheaf Ext groups is required. In particular,
the argument does not assert that a second-extension
obstruction group vanishes.

\section{Scope}

The general two-power theorem classifies lifts after existence,
and its direct finite-free proof identifies the coefficient with
an ordinary sheaf module. The rank-two example makes the
single-power weakening false even in that class. The rank-six example
shows why this classification result must remain conditional
on existence. Determining optimal finite-power hypotheses
for the complete Lie-Ext obstruction theorem remains a separate
problem; Corollary~\ref{cor-all-powers} assumes every scalar power.

\appendix
\section{The derived Lie coefficient and the comparison}\label{app-comparison}

This appendix gives the coefficient bridge used in
Section~\ref{sec-general}. The construction is Illusie's:
the corrected book locator is VII, 4.1.6, identified by the
October 1972 addendum to \cite[p.~187]{Halifax}. We use the
associative all-suspension model explained in
\cite[Appendix, pp.~118--123]{Breen}, together with the canonical
Mac Lane resolution in \cite[Section 3, pp.~72--75]{Breen}.
The details below specify the derived coefficient and prove the
adjunction and geometric comparisons needed for the theorem.
The presentation draws on the AI-generated stable-ring, diagonal,
spectral-Ext and Lie-complex expositions in \cite{CourseComparison};
the human theorem and construction attributions are those just stated.

\subsection{Stable rings and their two-degree window}

Work on \(\mathcal E_S\), which has enough points
\cite[Tag 06VX]{Stacks}. For an abelian sheaf \(E\), its
\(n\)-fold nerve has multidegree
\[
 E\langle n\rangle(p_1,\ldots,p_n)
   =E^{\prod_i\{1,\ldots,p_i\}}.
\]
A face adds adjacent entries and a degeneracy inserts zero.
Use every coordinate-insertion suspension, indexed by the
category \(\mathcal I\) of finite ordered sets and increasing
injections, including the empty set. Replace this diagram by its
simplicial replacement: in degree \(q\), a summand indexed by
\(\sigma=(i_0\to\cdots\to i_q)\) has the value at \(i_0\).
A face deleting the first vertex uses the structure map; the other
faces compose or delete arrows. Concatenation of ordered sets
and external products give the associative pairings. Keeping all
suspensions is essential for these pairings.

Apply the free abelian sheaf functor, reduce in every nerve
coordinate, desuspend once in each coordinate, and take the
diagonal. Reduction and desuspension mean, on the
normalized multicomplex, discarding the coordinate hyperplanes
and translating each remaining index down by one. Write the
resulting simplicial ring as \(\mathbb Z^{\mathrm{st}}(A)\),
and its module associated to an \(A\)-module \(E\) as
\(\mathbb Z^{\mathrm{st}}(E)\). Let
\[
 B_A=N\mathbb Z^{\mathrm{st}}(A),\qquad
 Z_A(E)=N\mathbb Z^{\mathrm{st}}(E),
\]
in nonpositive cochain degrees. Their terms are direct sums of
direct summands of free abelian sheaves on finite powers; hence
they are integrally flat. The augmentation is induced by
\([a]\mapsto a\) on every ordinal summand, not by projection
onto a single summand.

We use two properties of this corrected stabilization:
\[
 H^0(B_A)=A,\quad H^{-1}(B_A)=0,
 \qquad
 A\otimes_{B_A}^{\mathbf L}Z_A(E)\simeq E.             \tag{A.1}
\]
The first two identities appear in
\cite[Remark 3.2(a), p.~75]{Breen}. The last is the canonical
Mac Lane map stated in \cite[(5.8.6.1), p.~187]{Halifax} and
realized by Breen's bar resolution. Its naturality matters here.
For clarity, its reduction to free modules is as follows.
For \(E=A\) it is the identity; stable additivity gives finite
free modules, and filtered colimits give arbitrary free modules.
A simplicial free resolution reduces the general case to these.
The shuffle comparison with its normalized double complex is
\(B_A\)-linear. After a K-flat right resolution of \(A\),
filter the total complex by its first finitely many normalized
resolution columns. The differential lowers that index, so these
are subcomplexes. The comparison is a quasi-isomorphism on each
finite filtration by induction on the number of columns, and on
the full complex by exactness of filtered colimits. This proves
the needed totalization assertion without an unbounded
spectral-sequence convergence assumption. On a topos with enough
points the canonical bar calculation can be checked at points;
this is precisely the scope used by Breen on p.~75.
The bar inputs here are the termwise flat integral stable ring
and stable module. Flatness of a bar resolution for an arbitrary
augmented algebra without such hypotheses is not being assumed.

Put
\[
 P_A=t_1B_A=(B_A^{-1}/dB_A^{-2}\longrightarrow B_A^0).
\]
By (A.1), \(w:P_A\to A\) is a quasi-isomorphism. The negative
term is the kernel of the surjection \(B_A^0\to A\), so both
terms are integrally flat. Define
\[
 R_A=P_A\otimes_{\mathbb Z}\OO,
 \quad B_A^{\OO}=B_A\otimes_{\mathbb Z}\OO,
 \quad \pi_{\OO}:B_A^{\OO}\longrightarrow R_A.
\]
Then \(R_A\) represents \(A\otimes_{\mathbb Z}^{\mathbf L}\OO\).
Right exactness of tensor and the normalization idempotents give
\(t_1(B_A^{\OO})=R_A\), even when \(\OO\) has integral torsion.
This does not make the whole stable ring quasi-isomorphic to
\(A\): already its next stable homology can be \(A/2A\)
\cite[Remark 3.2(a)]{Breen}.

\begin{lemma}[The two-degree restriction]\label{lem-window}
For a nonpositive DG ring \(B\), restriction along \(B\to t_1B\)
is an equivalence on the full subcategories with cohomology in
\([n,n+1]\).
\end{lemma}

\begin{proof}
Shift to \([0,1]\). Every such object has the strict representative
\(\tau_{\geq0}\tau_{\leq1}M\), concentrated in degrees zero and
one. These are DG-module truncations because \(B\) is nonpositive.
Terms below degree minus one act by zero. The differential of a
degree-minus-two element also acts by zero: its only possible
action is on the top degree, where Leibniz and the vanishing of
the product with that element give zero. Thus the action factors
through \(t_1B\).

For a derived roof between two strict representatives, truncate
the middle first above one and then below zero. Both arrows
descend, the left remains a quasi-isomorphism, and the new middle
factors through \(t_1B\). This proves fullness as well as essential
surjectivity. Equalities of roofs admit common refinements;
truncate those too. Homotopies descend, with only their degree-one
to degree-zero component remaining, and are \(t_1B\)-linear.
This proves faithfulness. No equivalence on all bounded objects
is asserted.
\end{proof}

For \(j:P_A\to R_A\), define the precise restriction convention
\[
 M|_A=w_!j^*M,\qquad M\in D(R_A),                    \tag{A.2}
\]
where \(w_!\) is derived extension along the quasi-isomorphism
\(w\). With \(\epsilon:B_A\to A\) and
\(\lambda:B_A\to B_A^{\OO}\), the structural square gives
\[
 \epsilon^*(M|_A)\simeq\lambda^*\pi_{\OO}^*M.        \tag{A.3}
\]
This retains the entire derived operator action.

\subsection{Diagonal adjunction and constant type}

Here are the diagram details behind the next comparison.
Let \(Q_A\) be the free abelian graded ring of the simplicial
replacement of the spectrum \(A\langle n\rangle\), before
reduction and desuspension. Multiplication concatenates the nerve
coordinates. Its graded module \(X_E\) is free abelian on the
corresponding spectrum of \(E\), with action induced by
\(A\times E\to E\). A graded module consists of modules at
these coordinate indices and structure maps; its action maps
\(Q_A(c)\otimes Y(c')\) to \(Y(c\otimes c')\).
Put \(Q_\Lambda=Q_A\otimes_{\mathbb Z}\Lambda\) for
\(\Lambda=\mathbb Z\) or \(\OO\).

For a complex \(Y\) of these modules, put
\(\bar Y=Y^{\mathrm{red}}(-1)\), its reduction and coordinatewise
desuspension. Let \(\Phi_\Lambda Y\) be the normalized total
double diagonal of \(\bar Y\). Before normalization its
degree \(k\) is
\[
 (\Delta^2\bar Y)_k
   =\bigoplus_{\sigma\in N_k\mathcal I}
        \bar Y_k(\sigma)(k,\ldots,k).
\]
The summand \(N_k\Delta^2\bar Y^i\) has total cochain degree \(i-k\),
with differential \(d_N+(-1)^kd_Y\); totalization uses direct
sums. In particular \(\Phi_{\mathbb Z}X_E=Z_A(E)\).
An object is of \emph{constant type} if, after forgetting the
operator action, it is the spectrum of a complex of abelian
sheaves in the derived category. Equivalently in the bounded
ranges used here, its cohomology diagrams are such spectra.

\begin{lemma}[Diagonal comparison]\label{lem-diagonal}
For a bounded-above source \(X\) and a bounded-below constant-type
target \(Y\), the natural comparison is an isomorphism
\[
 R\Hom_{Q_\Lambda}(X,Y)
 \simeq
 R\Hom_{B_A\otimes\Lambda}
       (\Phi_\Lambda X,\Phi_\Lambda Y).               \tag{A.4}
\]
On bounded constant-type objects, \(\Phi_\Lambda\) is exact and
fully faithful.
\end{lemma}

\begin{proof}
Reduction and translation are exact on normalized multicomplexes;
they identify reduced spectral diagrams with diagrams whose
inserted coordinates have index zero. The adjunction to reduction
therefore reduces (A.4) to the unreduced diagonal adjunction with
a constant target.

We give that adjunction explicitly. The left adjoint to forgetting
the graded action is
\[
 \operatorname{ind}(L)_q(c)=
 \bigoplus_{c=c_1\otimes c_2}
 Q_\Lambda{}_q(c_1)\otimes_\Lambda L_q(c_2).           \tag{A.5}
\]
Concatenation on the coordinate categories is a discrete
opfibration: for fixed ordinal lengths it is the isomorphism
from the product of the two coordinate categories to the
concatenated one; an arrow of simplicial replacements first
applies its strict monoidal transition and then has that unique
lift. Hence (A.5) is the actual left Kan extension on the total
category. Its unit is the summand \((1,c)\), and extension of a
map applies the module action on every summand. The components
of \(Q_\Lambda\) are flat over \(\Lambda\), so induction is
exact. For \(\Lambda=\OO\) this is flatness over \(\OO\),
not over \(\mathbb Z\).

The diagonal of (A.5) is the simplicial tensor product of the
diagonals. Shuffle gives its linear quasi-isomorphism from
\((B_A\otimes\Lambda)\otimes_\Lambda N\Delta^2L\).
It respects the induction unit. For constant targets the remaining
adjunction is derived colimit: on induced diagrams the relevant
simplicial objects are representable simplices, whose augmented
chains contract. The residual replacement over \(\mathcal I\)
contracts by prefixing its initial empty ordinal. These are
chain homotopies before tensoring, so the constant target need
not be flat. Thus (A.4) holds for induced sources, with its stated
natural map.

Resolve an arbitrary bounded-above source by induced modules.
A sufficiently low truncation has the same maps into the fixed
bounded-below target: its remainder and its shift have cohomology
strictly below the target, also after the normalized diagonal.
Finite d\'evissage proves (A.4). All totalizations may equivalently
be filtered by finitely many normalized columns, followed by
exact filtered colimit, as in (A.1).

For completeness, the constant-type criterion follows from the
unit into the constant diagram on the derived colimit. It is an
isomorphism on shifted constant objects by the explicit
contraction, hence on their finite truncation extensions. The
arbitrarily negative remainder cannot affect a fixed cohomology
degree because the diagonal preserves the upper bound. This
proves the asserted essential-image criterion and the last
statement.
\end{proof}

\subsection{Coefficients over the derived operator ring}

The essential image of the last fully faithful functor is closed
under cones. For a module \(H\) over
\(H^0(R_A)=A\otimes\OO\), its usual spectrum has diagonal
\(\pi_{\OO}^*H\). Finite cohomological truncations therefore show
that \(\pi_{\OO}^*M\) belongs to this image for every
\(M\in D^b(R_A)\). There is a functor \(\Psi\), with a natural
comparison
\[
 \Phi_{\OO}\Psi(M)\simeq\pi_{\OO}^*M,                \tag{A.6}
\]
uniquely specified by this property and constant type.
It is exact and preserves cohomological bounds. By
Lemma~\ref{lem-window}, it is fully faithful on each two-degree
window; full faithfulness on all bounded complexes is not needed.
Evaluation at the empty-ordinal vertex recovers the underlying
complex of \(M\), by the same contractible-nerve homotopy.

Tensoring with a K-flat \(\OO\)-resolution commutes with the
normalization idempotents and every direct sum in the diagonal.
For a spectrum its finite products are finite direct sums, with
integer-matrix structure maps. Finite cohomological d\'evissage
therefore gives, whenever the result is bounded,
\[
 \Psi(M)\otimes_{\OO}^{\mathbf L}J
  \simeq\Psi(M\otimes_{\OO}^{\mathbf L}J).             \tag{A.7}
\]
This uses preservation of the displayed infinite direct sums by
tensor; bare additivity of an arbitrary functor would not suffice.

For \(Y=\Psi(M)\), forget \(\OO\)-coefficients in (A.6).
The underlying diagonal is unchanged. Equations (A.3), (A.4),
and the adjunction induced by the canonical map (A.1) give
\[
 \begin{aligned}
 R\Hom_{Q_A}(X_E,\Psi(M)|_{Q_A})
 &\simeq R\Hom_{B_A}(Z_A(E),\epsilon^*(M|_A))\\
 &\simeq R\Hom_A(E,M|_A).
 \end{aligned}                                        \tag{A.8}
\]
All maps are induced by induction units, shuffle and the stable
augmentation, so the isomorphism is natural and additive.
It does not arise by changing the ordinary coefficient ring in
an Ext group without a derived comparison.

\subsection{The geometric coefficient and the complete nerve}

For a flat, locally finitely presented commutative group scheme,
\(\ell_G=Le^*L_{G/S}\) is perfect of Tor amplitude \([-1,0]\)
\cite[Section 2.1, p.~157]{Illusie1985}. Its dual on the big
fppf site has amplitude \([0,1]\). These are Tor-amplitude
statements, not a smoothness criterion based only on the
vanishing of one cohomology sheaf.

Let \(N(A,G)\to N(A,S)\) be the action nerve of the two
simplicial replacements above: in action degree \(a\), its
objects are products of \(a\) scalar-spectrum factors and one
module-spectrum factor. Every level is therefore
\(A^p\times G^q\to A^p\). Faces compose scalar actions or add
nerve entries, and degeneracies insert units or zeros. This is
the complete spectral diagram. It records the module axioms:
edge projections recover every coordinate, the additive nerve
recovers addition, and concatenation recovers the bilinear action.
Conversely those operations determine all its arrows. Thus its
marked flat deformations, when all ideals have the prescribed
form, are exactly the marked module-scheme lifts.

Write \(BA\) for the topos of equivariant objects for the scalar
spectral action. Its integral modules are \(Q_A\)-modules, by
the universal property of the free abelian sheaf. Localization at
the module spectrum gives \(B_G\to BA\). Its inverse image is
exact and has exact extension by zero as left adjoint. That left
adjoint sends the constant integral module to \(X_G\).
Consequently, on the same injective resolution,
\[
 R\Gamma(B_G,p^*Y)=R\Hom_{Q_A}(X_G,Y).                 \tag{A.9}
\]

The passage from equivariant objects to the second total topos of
the action nerve is fully faithful on bounded derived objects.
Here is the descent argument in this particular setting. The
vertex maps are localizations, so their inverse images preserve
injectives, having exact extension-by-zero left adjoints. After
d\'ecalage the augmentation is an augmented simplicial object
over the initial vertex, again with localization transition
maps. For a coinduced injective its augmented cochain complex
contracts by insertion of the unit. The usual coinduced
resolution, evaluated in both nerve directions, therefore
computes its cohomology by the same injective complex. Bounded
truncations extend this comparison to bounded complexes. Its
essential image is precisely the objects whose transition maps
retaining the module factor are quasi-isomorphisms: the unit is
an isomorphism on those objects by the same augmented contraction.
This argument uses both sides of the action nerve and its actual
localizations.

The dual co-Lie complex of
\(N(A,G)\to N(A,S)\) has those invertible transitions, because
the corresponding squares retain \(G^q\) and are cartesian.
Flat base change for \(G\) applies even if \(A\) is nonflat.
It consequently descends to a bounded \(Q_{\OO}\)-module.
On action degree zero, product decomposition of the co-Lie
complex and the additive nerve maps identify its underlying
cohomology with the spectrum of the ordinary dual co-Lie
cohomology. Lemma~\ref{lem-diagonal} gives constant type.
Lemma~\ref{lem-window} and (A.6) now provide a unique object
\[
 {}_A\ell_G^\vee\in D^{[0,1]}(R_A)
\]
together with the required comparison to that descended object.
Uniqueness means uniqueness of the object with its comparison,
and makes the construction functorial in \(G\).
Evaluation at the distinguished vertex identifies its underlying
\(\OO\)-complex with the ordinary dual co-Lie complex. The
level-one tautological scalar section identifies its cohomology
action with the differential of the scalar action. This constructs
the object used in Theorem~\ref{thm-general}, rather than assuming
that an action on cohomology automatically lifts to the complex.

\begin{proposition}[Illusie's cotangent comparison]\label{prop-cotangent-comparison}
For the complete diagram \(X=N(A,G)\to Y=N(A,S)\) and a
quasi-coherent ideal coefficient \(I\), there is a natural
isomorphism
\[
 R\Hom_{\OO_X}(L_{X/Y},p_X^*I)
 \simeq R\Hom_A(G,M_G(I)).                            \tag{A.10}
\]
The left side is formed on the total Zariski ringed topos.
In particular the isomorphisms in degrees zero and one are
natural homomorphisms, compatible with addition of extensions.
\end{proposition}

\begin{proof}
At every group level the shear
\((g,h)\mapsto(g,g+h)\) identifies the relative cotangent complex
with the pullback of the co-Lie complex. It commutes with group
homomorphisms, so it gives an isomorphism on the whole diagram.
After passage to the big fppf site, perfect duality identifies
its Hom into the coefficient with the pullback of the dual
co-Lie complex tensored with that coefficient. On homogeneous
cochains the evaluation map is
\[
 \varphi\otimes x\longmapsto
 \bigl(y\longmapsto(-1)^{|x||y|}\varphi(y)\otimes x\bigr).
\]
This is the tensor-Hom chain map and commutes with the degree-zero
diagram transitions.

We specify the derived-Hom computation to distinguish the two
total topoi. Resolve the first variable by a bounded-above complex
of sums of induced levelwise-flat modules, and the coefficient by
a bounded-below injective complex. The mixed internal Hom on the
second total topos has global sections equal to the ordinary Hom
complex on the first total topos, term by term. Its coinduced
terms are injective: restriction is exact and internal Hom from
a flat module preserves injectives. These resolutions thus give
the required derived identification. Different flat choices are
compared through a common quasi-isomorphism refinement; internal
Hom into the fixed injective resolution preserves those
quasi-isomorphisms. No homotopy equivalence of arbitrary flat
resolutions is required.

Put \(M'={}_A\ell_G^\vee\otimes_{\OO}^{\mathbf L}\varepsilon^*I\).
It is bounded, since the underlying dual co-Lie complex is
perfect. The shear, the preceding duality, descent and (A.7)
identify the left side on the big site with
\[
 R\Gamma\bigl(\operatorname{Top}^{\mathrm o}N(A,G),
       p^*\operatorname{ner}^{\mathrm o}\Psi(M')\bigr).
\]
Here \(\operatorname{Top}^{\mathrm o}\) denotes the second total
topos, with covariant transition maps on the dual coefficients.
Second-nerve descent and (A.9) turn this into
\(R\Hom_{Q_A}(X_G,\Psi(M')|_{Q_A})\).
Equation (A.8) gives \(R\Hom_A(G,M'|_A)\), as required.

Finally, the Zariski coefficient is quasi-coherent in degree zero.
Its ordinary pullback to the big site is
\(\varepsilon^*p_X^*I=\tau_{\geq0}L\varepsilon^*p_X^*I\).
Quasi-coherent cohomology comparison
\cite[Tag 03DW]{Stacks}, applied levelwise with the exact localized
induction functors, gives the same derived Hom. Pullbacks of
quasi-coherent modules compose, so that coefficient is the
restriction of \(\varepsilon^*I\) at every level. The argument
uses this degree-zero coefficient, not an untruncated derived
pullback in its place. Every map in the displayed chain is natural
in the coefficient and induced by the stated adjunctions and
augmentations. It therefore preserves the addition used in
Section~\ref{sec-general}.
\end{proof}

\end{document}